\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace,tikz}
\usepackage{microtype}
\usepackage[a4paper,left=25mm,right=25mm,top=24mm,bottom=24mm,headheight=15pt,headsep=8mm,footskip=9mm]{geometry}
\usetikzlibrary{arrows.meta}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
  \pdfglyphtounicode{hatwide}{0302}
  \pdfglyphtounicode{hatwider}{0302}
  \pdfglyphtounicode{hatwidest}{0302}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\definecolor{ink}{HTML}{183D55}
\definecolor{pine}{HTML}{07685F}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={A four-element counterexample to Park's conjecture},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{main}{Theorem A}
\newtheorem*{logic}{Theorem B}
\newtheorem*{lift}{Theorem C}
\newcommand{\A}{\mathbf A}
\newcommand{\B}{\mathbf B}
\newcommand{\D}{\mathbf D}
\newcommand{\Y}{\mathbf Y}
\newcommand{\Salg}{\mathbf S}
\newcommand{\Z}{\mathbf Z}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\R}{\mathcal R}
\newcommand{\U}{\mathcal U}
\newcommand{\id}{\mathrm{id}}
\newcommand{\AC}{\mathsf{AC}^0}
\newcommand{\zer}{\mathbf 0}
\newcommand{\topvec}{\boldsymbol\alpha}
\newcommand{\mk}{\diamond}
\DeclareMathOperator{\Var}{Var}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\title[Park's conjecture]{A four-element counterexample to Park's conjecture}
\author{Mingchang Liu}
\date{}
\begin{abstract}
We construct a four-element algebra of finite signature whose variety
has no finite identity basis, although every subdirectly irreducible
member has at most four elements. This disproves Park's conjecture.
No first-order sentence recognizes the finite members of this variety,
answering a question of Ham and Jackson. On inputs of order at
most \(N\), the least quantifier rank required is
\(\log_2\log_2 N+O(1)\), even with unary counting quantifiers.
A five-element idempotent algebra yields the same negative answers and the same rank estimate.
\end{abstract}
\maketitle

\section{Introduction}

A variety has a \emph{finite residual bound} if a single integer
bounds the orders of its subdirectly irreducible members. In a finite
signature there are then only finitely many up to isomorphism. Their
product generates the variety. Must the variety have a finite identity basis?

This question \cite[Problem 1.3]{Extending} is often attributed to
J\'onsson \cite[\S4]{JM}. Park conjectured an affirmative answer
in his 1976 thesis \cite{Park,KSW}. We give a counterexample.

\begin{main}
There is a four-element algebra \(\A\) with four unary and three
binary operations such that \(\V=\Var(\A)\) has no finite identity basis. Up to isomorphism
\(\V\) has exactly five subdirectly irreducible members, of orders
\(4,3,3,2,2\). Every proper subvariety of \(\V\) is finitely based.
\end{main}

Algebras are nonempty and may be infinite. We abbreviate
\emph{subdirectly irreducible} to \emph{irreducible}. This means
that the algebra has a least nonzero congruence.

Park's conjecture grew out of Baker's finite basis theorem for
congruence distributive varieties \cite{Baker}. McKenzie \cite{Mck}
proved it for congruence modular varieties and Willard \cite{Will}
for congruence meet-semidistributive varieties. The difference-term theorem
of Kearnes, Szendrei and Willard \cite{KSW}, with the repair
in \cite{repair}, includes both results. Our algebra has a two-element
quotient \(\Z\) on which every term is a projection or a constant.
It is abelian by the term condition, so a difference term would
have to be a Mal'cev term on it, which is impossible.

On arbitrary algebras, a first-order definition of a variety implies
a finite basis by compactness. Could one sentence still recognize
membership on finite inputs? Ham and Jackson \cite[\S1.2 and Corollary 6.3]{HJ}
ask this question under Park's hypotheses and give a positive answer
for semilattice-based algebras. Their formulation uses the pseudovariety
generated by a finite algebra. This consists of all finite members
of its variety, since each is a quotient of a finitely generated free
algebra, which embeds by evaluation in a finite power of the generator.

\begin{logic}
No first-order sentence defines \(\V\) among finite algebras.
On inputs of order at most \(N\), the least quantifier rank of a
defining sentence is \(\log_2\log_2 N+O(1)\) as \(N\to\infty\),
with or without unary counting quantifiers.
\end{logic}

On the states \(0,1,\alpha\) of \(\A\), the map \(t(z,-)\) acts
identically unless \(z\) is the fourth element \(e\), when it replaces
\(\alpha\) by \(0\). Thus we can delete \(\alpha\) one coordinate at a
time in a power.

Split the origin of \(\{0,1,\alpha\}^k\) into two points. From the
all-\(\alpha\) vector we reach the wrong origin only after all \(k\)
deletions. Omit one deletion and a homomorphism separates the origins,
ruling out a finite basis (Section~\ref{sec:split}). For the residual bound we use two
maps \(g,q\) recording the support and the \(\alpha\)-positions.
Subject to finitely many local laws, membership is equivalent to
injectivity of \((g,q)\) on the union of the Boolean elements and
the states reached by deletions from values of the unary operation
\(h\) (Theorem~\ref{th:represent}).

For Theorem~B we double the face \(\{0,\alpha\}^k\). A member and a
nonmember then differ only in how deletions move between copies.
Sections~\ref{sec:length} and~\ref{sec:fo} bound the length of a
shortest failed identity and show that membership lies in logarithmic
space but outside the constant-depth circuit class \(\AC\).

\begin{lift}
A five-element idempotent algebra generates a variety with no finite
identity basis. Its finite members are not first-order definable and
satisfy the rank estimate in Theorem~B. Its seven irreducibles have
orders \(5,4,4,3,3,2,2\). Every proper subvariety is finitely based.
\end{lift}

Here idempotent means that every basic operation satisfies
\(f(x,\ldots,x)=x\). Section~\ref{sec:lift} gives a general construction
that preserves finite basability and finite first-order definability
in both directions.

\section{Splitting the origin}\label{sec:split}

Write \(Y_0=\{0,1,\alpha\}\) for the set of states.
On \(Y_0\cup\{e\}\)
define the operations of \(\A\) as follows, with meet and join
taken in \(0<1\).
\[
\renewcommand{\arraystretch}{1.1}
\begin{array}{c@{\quad}cccc}
 x&0&1&\alpha&e\\ \midrule
 d(x)&0&1&\alpha&0\\
 g(x)&0&1&1&0\\
 q(x)&0&0&1&0\\
 h(x)&\alpha&1&1&\alpha
\end{array}
\qquad
\begin{aligned}
 m(x,y)&=g(x)\wedge g(y),\\
 j(x,y)&=g(x)\vee g(y),\\
 t(z,y)&=\begin{cases}
 0&z=e,\ y=\alpha,\\
 d(y)&\text{otherwise}.
 \end{cases}
\end{aligned}
\]
Every operation returns a state. On states \(t(e,-)\) deletes \(\alpha\)
by replacing it with \(0\), and \(t(z,-)\) is the identity if \(z\ne e\).
The maps \(g,q\) distinguish the states by the pairs
\((0,0),(1,0),(1,1)\), respectively.

For a word \(I=(z_1,\ldots,z_k)\) let \(T_I\) apply \(t(z_1,-),\ldots,
t(z_k,-)\) in this order. Write \(T_z=t(z,-)\) for a single letter.
Since \(qg(v)\) is constantly \(0\), the term
\(X=h(qg(v))\) is constantly \(\alpha\). Put \(D_I=g(T_I X)\).
In \(\A\) we can recover \(D_I\) by
applying the same word to \(h(D_I)\).
\begin{equation}\label{eq:split}
                         T_Ih(D_I)\approx D_I .
\end{equation}
If \(I\) contains \(e\), then \(D_I=0\) and the word deletes \(h(0)\).
Otherwise \(D_I=1=h(1)\). For \(k>0\) take \(v=z_1\), so \eqref{eq:split}
uses exactly \(k\) variables.

\subsection*{A spare coordinate}
We shall use the two-element algebra \(\Salg\) on \(\{o,s\}\) in
which \(d\) is the identity, \(t\) the second projection, and every
other operation constant \(o\). Write \(\Y\) for the state subalgebra
of \(\A\). Map \(\Y^2\) onto \(\Salg\) by sending just
\((0,\alpha),(\alpha,0)\) to \(s\). This is a homomorphism since
\(g,q,m,j\) never return \(\alpha\) and \(h\) never returns \(0\).
Thus \(\Salg\in\V\).

For \(k\ge2\) take the state set \(Y_0^k\cup\{*\}\), and adjoin
parameters \(e_1,\ldots,e_k\) to form \(\B_k\). Write \(\zer,\topvec\)
for the constant vectors with entries \(0,\alpha\). The map \(d\)
fixes states and sends the parameters to \(\zer\). Evaluate \(g,q,h,m,j\)
coordinatewise, reading \(*\) and the parameters as \(\zer\) and
returning vectors in \(Y_0^k\).

For \(t(z,y)\), first take \(d(y)\). If \(z\) is a state, stop there.
For \(z=e_i\) apply \(P_i\), which fixes \(\zer,*\) and replaces
\(\alpha\) in coordinate \(i\) by \(0\) when present, with one exception.
If a nonzero vector would become \(\zer\), return \(*\) instead.
Thus the word \(I=(e_1,\ldots,e_k)\) takes \(\topvec\) to \(*\).
Now \(D_I=g(*)=\zer\), so \eqref{eq:split} would give \(*=\zer\).
See Figure~\ref{fig:split} for \(k=2\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line width=.75pt,draw=ink,
  pt/.style={inner sep=3.5pt,text=ink},
  org/.style={pt,draw=ink,line width=.5pt,rounded corners=2.5pt,fill=white,
              inner sep=2.5pt,minimum width=19pt,minimum height=15pt},
  lab/.style={font=\small,text=ink,inner sep=2pt},
  fib/.style={font=\small,text=pine}]
\draw[draw=ink!30,line width=.5pt,rounded corners=5pt]
  (-1.05,1.31) rectangle (7.2,2.39);
\filldraw[draw=pine,fill=pine!15,line width=.5pt,rounded corners=5pt]
  (-1.05,-.54) rectangle (7.2,.54);
\node[fib,anchor=west] at (7.4,1.85) {\(\mapsto o\)};
\node[fib,anchor=west] at (7.4,0) {\(\mapsto s\)};
\node[pt]  (aa) at (0,1.85)   {\((\alpha,\alpha)\)};
\node[pt]  (oa) at (3.1,1.85) {\((0,\alpha)\)};
\node[org] (oo) at (6.2,1.85) {\((0,0)\)};
\node[pt]  (ao) at (0,0)      {\((\alpha,0)\)};
\node[org] (st) at (3.1,0)    {\(*\)};
\draw[->] (aa)--node[lab,above]{\(P_1\)}(oa);
\draw[->] (ao)--node[lab,above]{\(P_1\)}(st);
\draw[->,dashed] (aa)--node[lab,left]{\(P_2\)}(ao);
\draw[->,dashed] (oa)--node[lab,left]{\(P_2\)}(st);
\draw[->] (st)--node[lab,pos=.44,above left=-1.2pt]{\(g\)}(oo);
\end{tikzpicture}
\caption{The boxes mark the two origins in \(\B_2\). Both deletion
orders lead to \(*\), and \(g(*)=(0,0)\). Removing \(e_2\) erases the
dashed arrows. The rows show how the homomorphism of
Proposition~\ref{pr:split} then separates the origins.}
\label{fig:split}
\end{figure}

\Needspace{6\baselineskip}
\begin{proposition}\label{pr:split}
Every identity of \(\A\) in fewer than \(k\) variables holds in
\(\B_k\). Consequently \(\A\) has no finite identity basis.
\end{proposition}

\begin{proof}
Forgetting the split gives a homomorphism \(\pi:\B_k\to\A^k\).
It sends \(*\) to \(\zer\), fixes \(Y_0^k\) pointwise and sends \(e_i\)
to the tuple with \(e\) in position \(i\) and zero elsewhere.
In particular the tuple for \(e_i\) acts only in position \(i\),
and the exceptional output of \(P_i\) projects to \(\zer\).
The only pair \(\pi\) fails to separate is \(\zer,*\).

Remove \(e_i\), as in Figure~\ref{fig:split} for \(i=2\). What remains is a subalgebra since no operation
produces a parameter. Map it to \(\Salg\) by assigning \(s\) to \(*\)
and to the vectors
\[
          x\in\{0,\alpha\}^k,\qquad x\ne\zer,\qquad x_i=0 .
\]
Assign \(o\) everywhere else. The label is unchanged by \(d\), and
\(g,q,h,m,j\) only return vectors labelled \(o\). Each remaining
\(P_\ell\) preserves the label. It changes neither coordinate \(i\)
nor the positions occupied by \(1\), and the vector it sends to \(*\)
has its only nonzero entry at \(\ell\ne i\). We have a homomorphism
separating the two origins. Together with \(\pi\) it gives an embedding
into \(\A^k\times\Salg\).

An assignment to fewer than \(k\) variables misses some \(e_i\), so it
satisfies every identity of \(\A\) in those variables. If a finite basis existed, we could choose \(k\ge2\) larger
than the number of variables in each of its identities. Then \(\B_k\)
would satisfy the basis but fail \eqref{eq:split}.
\end{proof}

\lead{The role of the residual bound}
Park's four-element algebra \cite{Park80} also has no finite
identity basis. Its variety contains a shift automorphism algebra
by the construction of Baker, McNulty and Werner
\cite[proof of Theorem 4.1 and Example 4.3]{BMW}. By Owens's theorem
\cite{Owens}, the subvariety generated by this algebra contains a
countably infinite irreducible. Local witnesses like those in
Proposition~\ref{pr:split} also occur in Jackson and McNulty's proof
for Lyndon's algebra \cite{JM}. It remains to show that
the irreducibles in \(\V\) have order at most four.

\section{Two kinds of separating maps}\label{sec:criterion}

In \(\B_k\) the two origins have the same pair of observations
\((g,q)\). Requiring this pair to distinguish all states would also
exclude \(\Salg\), which belongs to \(\V\). The difference is that
\(*\) can be reached from \(h(\zer)\) by deletions, whereas \(s\)
cannot be reached from \(h(o)\). We shall need injectivity only on
Boolean elements and the states reachable from values of \(h\).

\subsection*{Local identities}
In \(\A^k\) the states \(Y=d(A^k)\) are the vectors in
\(\{0,1,\alpha\}^k\). Identify the Boolean vectors \(G=g(A^k)\)
with subsets of \(\{1,\ldots,k\}\). For a state \(y\), its
\emph{record} \(r(y)=(gy,qy)\) gives its support and its set of
\(\alpha\)-positions. Write \(T_z=t(z,-)|_Y\). The set
\(\delta_z=gT_zh(\zer)\) consists of the positions where \(T_z\) leaves
\(\alpha\) untouched.

In any algebra \(\B\) of this signature call \(Y=d(B)\) the states
and put \(G=g(B)\). The three groups of identities below describe the
Boolean operations, the commuting deletions and the effect of
deletion on records. Together they form a finite set \(\R\). A variable ranging over \(Y\) or \(G\) abbreviates a term
\(d(x)\) or \(g(x)\) with a fresh variable. Require
\(qg(v)=qg(w)\) and \(gh(v)=gh(w)\), writing \(0,1\) for
the respective values.

\begin{enumerate}
\item[\textup{(R1)}] Require \(dF=F\) for every basic operation \(F\), and
\[
     gg=g,\qquad gd=g,\qquad qd=q,\qquad gq=q,\qquad
     hg=h,\qquad h(1)=1.
\]
On \(G\) require the bounded distributive lattice laws with
\(\wedge=m,\ \vee=j,\ 0,1\) and both complement laws for
\(\neg=qh\). Allow \(0=1\) and write \(a\le b\) for \(a\wedge b=a\).
For \(f=m,j\) require
\(gf=f\) and \(f(x,y)=f(gx,gy)\).
\item[\textup{(R2)}] Require \(t(z,x)=t(z,dx)\) and, on \(Y\),
\[
 T_{dz}=\id_Y,\quad T_z(dz)=dz,\quad T_z^2=T_z,\quad
 T_zT_w=T_wT_z,\quad T_z|_G=\id_G.
\]
\Needspace{5\baselineskip}
\item[\textup{(R3)}] For \(y\in Y,\ u\in G,\ z\in B\) require
\begin{equation}\label{eq:local}
\begin{gathered}
 qy\le gy,\quad r(u)=(u,0),\quad r(h(y))=(1,\neg gy),\quad g(dz)\le\delta_z,\\
 r(T_zy)=\bigl(gy\wedge(\neg qy\vee\delta_z),\ qy\wedge\delta_z\bigr).
\end{gathered}
\end{equation}

\end{enumerate}
All three groups hold in \(\A\). In (R1), \(qh\) complements the
Boolean values. In (R3), \(\delta_z=0\) just when \(z=e\), in which
case the last line replaces \((1,1)\) by \((0,0)\) and fixes the other
records. In any model, (R1) makes \(d,g\) retractions onto \(Y,G\)
with \(G\subseteq Y\), and (R2) allows us to ignore repetitions
and order in a word. We shall use \(T_z(dz)=dz\) and
\(g(dz)\le\delta_z\) to respect \(d\) outside \(Y\).

In a model of \(\R\), for a word \(I\) and \(u\in G\), put
\[
 L_I(u)=T_Ih(u),\qquad \delta_I=\bigwedge_{z\in I}\delta_z,\qquad
 \U=G\cup\bigcup_I L_I(G).
\]
The empty word acts identically and its meet is \(1\).
We claim that
\begin{equation}\label{eq:word}
 r(L_I(u))=(u\vee\delta_I,\ \neg u\wedge\delta_I).
\end{equation}
Appending a letter \(z\) meets the second entry with \(\delta_z\)
and changes the first to
\((u\vee\delta_I)\wedge(u\vee\neg\delta_I\vee\delta_z)
 =u\vee(\delta_I\wedge\delta_z)\).
In particular \(\delta_I=gL_I(0)\), and the record \((p,s)\) recovers
the starting value \(u=p\wedge\neg s\).

In \(\A^k\), \(\delta_I\) consists of the positions where no
letter deletes \(\alpha\). Thus \(L_I(u)\) is \(1\) on \(u\),
\(\alpha\) on \(\delta_I\setminus u\), and \(0\) elsewhere.

\subsection*{The second separating algebra}
In \(\Salg\) every action fixes \(s\). To separate states outside
\(\U\) we shall also need an action sending \(s\) to \(o\).
Extend \(\Salg\) by an element \(\epsilon\) with \(d\epsilon=o\). In this algebra \(\D\) set
\(t(z,x)=dx\) unless \(z=\epsilon\), when the output is \(o\).
The operations \(g,q,h,m,j\) are constant \(o\).
The map \(\Y^2\to\Salg\) from Section~\ref{sec:split} extends to a
surjection
\[
           Y_0^2\cup\{(e,e)\}\ \longrightarrow\ D,\qquad
           (e,e)\longmapsto\epsilon .
\]
The domain is a subalgebra of \(\A^2\). Simultaneous deletion
returns a Boolean pair and \(d(e,e)=(0,0)\), so the extension is a
homomorphism. Thus \(\D\in\V\).

\begin{theorem}\label{th:represent}
For any algebra \(\B\) of this signature the following are equivalent.
\begin{enumerate}
\item[\textup{(i)}] \(\B\in\V\).
\item[\textup{(ii)}] \(\B\models\R\) and \(r\) is injective on \(\U\).
\item[\textup{(iii)}] \(\B\) embeds in a product of copies of \(\A\) and \(\D\).
\end{enumerate}
\end{theorem}

\begin{proof}
We first show that identities force injectivity on \(\U\). Boolean
evaluations will then separate states with different records, and
\(\D\) will separate the remaining pairs.

\lead{From (i) to (ii)}
In a power of \(\A\) we have two tests.
If \(\delta_I\le u\), no \(\alpha\) survives, so \(L_I(u)=u\).
If \(\delta_I\wedge\neg\delta_z\le u\), no surviving \(\alpha\) can
be deleted by \(z\), so \(T_z\) fixes \(L_I(u)\).

Both implications can be written as identities. To impose a comparison
when \(c\le u\), replace \(u\) by \(u\vee c\). This ensures the
inequality and leaves \(u\) unchanged whenever it already holds.
We obtain, for \(u\in G\),
\begin{equation}\label{eq:comp}
\begin{aligned}
 F_I:\quad &L_I(w)=w &&\text{for } w=u\vee\delta_I,\\
 H_{I,z}:\quad &T_zL_I(w)=L_I(w)
                  &&\text{for } w=u\vee(\delta_I\wedge\neg\delta_z).
\end{aligned}
\end{equation}
These identities hold in \(\A\) by the two observations above.
With the indicated terms substituted for \(w\), they therefore hold
throughout \(\V\).

Suppose two values \(L_I(u),L_J(v)\) have the same record. Formula
\eqref{eq:word} gives \(u=v\) and
\(\neg u\wedge\delta_I=\neg u\wedge\delta_J\).
For each letter \(z\) of \(J\), the common Boolean value lies below
\(\delta_J\le\delta_z\). Hence \(\delta_I\wedge\neg\delta_z\le u\),
so \(H_{I,z}\) says that
\(T_z\) fixes \(L_I(u)\). Interchanging the words gives
\[
  L_I(u)=T_JT_Ih(u)=T_IT_Jh(u)=L_J(u).
\]
If \(L_I(u)\) has the record of a Boolean element, that element
is \(u\) and \(\delta_I\le u\), so \(F_I\) gives equality. This proves
injectivity using only \(\R\) and \eqref{eq:comp}.

Now assume (ii). For (iii) it suffices to separate each distinct
pair by a homomorphism to \(\A\) or \(\D\).

\lead{Different records}
Given a Boolean homomorphism \(c:G\to\{0,1\}\), send a state \(y\)
to the state of \(\A\) with record \((c(gy),c(qy))\). Send
\(z\notin Y\) to \(e\) if \(c(\delta_z)=0\), and otherwise to the
image of \(dz\). In the former case \(dz\) maps to \(0\) by
\eqref{eq:local}. For a state \(z\) we have \(\delta_z=1\).
Thus \(d\) is respected and the image acts by deletion exactly when
\(c(\delta_z)=0\). Equation~\eqref{eq:local} verifies \(t\) and \(h\) on states.
The laws \(t(z,x)=t(z,dx)\) and \(hg=h\) extend the check to all
inputs. For \(g,q\) use \(gd=g,\ qd=q\) and \(r(u)=(u,0)\) on
\(G\). The Boolean laws give \(m,j\). By the Boolean
prime ideal theorem the maps \(c\) separate distinct elements of \(G\),
so these homomorphisms separate states with unequal records.
If \(G\) is trivial there are no such pairs.

\lead{States outside \(\U\)}
Write \(x\leadsto p\) if \(T_Ix=p\) for some word \(I\).
Every letter used to reach \(p\) fixes \(p\), by commutativity and
idempotence. Reachability is a partial order. If \(T_I x=p\)
and \(T_Jp=x\), then \(T_Jx=x\), whence
\(x=T_JT_Ix=T_IT_Jx=T_Ix=p\).

Fix \(p\in Y\setminus\U\). Give a state \(x\) the label
\(\lambda_p(x)=s\) if \(x\leadsto p\) and \(o\) otherwise. Then
\begin{equation}\label{eq:fix}
 \lambda_p(T_zx)=
 \begin{cases}
 \lambda_p(x)&T_zp=p,\\
 o&T_zp\ne p .
 \end{cases}
\end{equation}
In fact a path from \(T_zx\) to \(p\) gives one from \(x\) using \(z\).
Conversely, if \(T_Ix=p\) and \(T_zp=p\), then \(T_IT_zx=p\).

Extend this labelling to a map into \(\D\). Give \(z\notin Y\)
label \(\epsilon\) if \(T_zp\ne p\), and \(\lambda_p(dz)\) otherwise.
In the first case \(dz\) cannot reach \(p\), since \(T_z\) fixes
\(dz\) and would have to fix \(p\). This proves compatibility with
\(d\), and \eqref{eq:fix} proves compatibility with \(t\).
All remaining operations take values in \(\U\), which is closed
under the actions, so their outputs have label \(o\).
This homomorphism separates \(p\) from every state in \(\U\).
For two states outside \(\U\), choose as target one that the other cannot reach.

\lead{Elements outside \(Y\)}
Send all states to \(o\) and assign each remaining element either
\(o\) or \(\epsilon\) freely. All operations on this two-element
subalgebra of \(\D\) are constant \(o\). These homomorphisms separate
every remaining pair. Taking the product of all the separating maps
gives the required embedding, allowing the empty product for a singleton. Finally (iii) implies (i) since \(\A,\D\in\V\).
\end{proof}

\lead{An identity basis}
The proof gives a basis of \(\V\) consisting of \(\R\) and the two
families in \eqref{eq:comp}. Embeddability in a power of
either factor alone has a finite test, allowing the empty power.
For \(\D\) it is \(\R\)
together with \(0=1\), since \(h(1)=1\) and \(T_z|_G=\id_G\)
then give \(\U=G=\{0\}\). For \(\A\) it is
\(\R\) together with the single implication
\[
 gx=gy,\quad qx=qy,\quad\delta_x=\delta_y\quad\Longrightarrow\quad x=y .
\]
This holds in \(\A\), and the Boolean maps in the proof separate
any two elements that differ on one of these three terms.

\subsection*{The five irreducibles}
A subdirectly irreducible algebra embedded in a product embeds in one
of the factors. Otherwise the coordinate kernels would all contain
its least nonzero congruence. The nontrivial subalgebras of \(\A,\D\)
are precisely
\[
             \A,\quad \Y,\quad \D,\quad \Salg,\quad
             \Z=\D|_{\{o,\epsilon\}}.
\]
The constants \(0,1,h(0)\) force all three states in a
subalgebra of \(\A\), and \(o\) lies in every subalgebra of \(\D\).

In \(\A\) an identification of distinct states identifies \(0,1\)
by \(g\) or \(q\), and then \(h\) identifies \(\alpha,1\). Identifying
\(e\) with a state identifies \(0,\alpha\) by \(t(-,\alpha)\).
Thus the collapse of the states is the least nonzero congruence,
and \(\Y\) is simple. In \(\D\) identifying \(\epsilon\) with
a state identifies \(o,s\) by \(t(-,s)\). The two-element algebras
are simple. They differ on \(d\), and \(\Y,\D\) have different sizes
of \(g\)-image. Collapsing the states of \(\A\) gives \(\Z\),
the quotient used in the introduction.

\begin{corollary}\label{cor:proper}
Every proper subvariety of \(\V\) is finitely based.
\end{corollary}
\begin{proof}
A proper subvariety excludes \(\A\). Its remaining irreducibles,
and hence all its members, satisfy
\begin{equation}\label{eq:proper}
                            t(z,h(y))\approx h(y).
\end{equation}
With \(\R\), this makes \(L_I=h|_G\) and \(\delta_I=1\) for every
word. Both laws in \eqref{eq:comp} follow. Hence \(\R\) and
\eqref{eq:proper} define the largest proper subvariety.

For any smaller subvariety add one of its identities failing in each
of the remaining irreducibles it excludes. There are at most four
such choices. Every irreducible model now belongs to the desired
subvariety, so the same holds for every model.
\end{proof}

This proves Theorem A and answers J\'onsson's stronger question
\cite[Problem 1.4]{Extending} in the negative. A
nontrivial \emph{finitely} subdirectly irreducible member, in which
two nonzero congruences always meet nontrivially, has at most four
elements. On any five distinct points the ten principal
congruences generated by pairs would have nonzero intersection.
Choose distinct \(a,b\) related by this intersection and a coordinate
map separating them. If it identified two of the five points, its kernel would
contain their principal congruence and hence \((a,b)\). So this map
would separate all five points, although its target has at most four
elements. A finite nontrivial algebra with this intersection property
is subdirectly irreducible. Thus the nontrivial members of this class
are precisely the five listed above. With or without the singleton,
the class is strictly elementary, since one sentence can describe a
finite list of finite operation tables.

\lead{The finite approximations}
For each \(k\ge2\) the witnesses \(\B_k\) are themselves subdirectly
irreducible. Any nonzero congruence identifies \(\zer\) and \(*\).
A pair involving a parameter gives different vectors by
applying \(t(-,\topvec)\). Every pair of distinct states except the two origins is
distinguished by \(g\) or \(q\). Meeting the resulting Boolean vectors
with a unit vector at a differing coordinate gives
\(\zer\equiv u\) for that unit vector \(u\). Apply \(h\) and all
deletions to obtain \(*\equiv u\), hence \(\zer\equiv *\). Since \(\ker\pi\) identifies only the two origins,
each proper quotient is a homomorphic image of \(\pi(\B_k)\)
and belongs to \(\V\).

The parameters generate \(\B_k\). They give \(\zer\) and \(\topvec\),
and the vectors \(gP_i\topvec\) are the Boolean complements of the
unit vectors. Thus all Boolean vectors are available. To make a nonzero
vector, apply \(h\) to the indicator of its \(1\)-positions and then
delete precisely its zero positions. The remaining state \(*\) is
obtained by deleting all coordinates of \(\topvec\). Every proper
subalgebra therefore misses a parameter and belongs to \(\V\).
In particular, any fixed finite set of identities of \(\V\) still
admits arbitrarily large subdirectly irreducible models.

\lead{A smaller language}
It suffices to retain \(h,t\) and \(b(x,y)=m(qx,qy)\). Indeed
\(qx=b(x,x)\), and with \(a=qh\) we have
\[
 g=a^2,\quad dx=t(gx,x),\quad
 m(x,y)=b(h(ax),h(ay)),\quad j(x,y)=a(m(ax,ay)).
\]
These term definitions preserve the congruences and finite basability.
For the latter, translate a basis and add identities recovering
the basic operations on translating back.

\section{How long can a first failure be?}\label{sec:length}

The witnesses \(\B_k\) require \(k\) variables and have \(3^k+k+1\)
elements. To bound the length and number of variables needed on an arbitrary
finite nonmember, we reverse this count. Each indispensable letter
in a shortest failed comparison gives a region of the Boolean
algebra on which all three state records can be chosen independently.
The same bound will tell us how far to test reachability in
Section~\ref{sec:fo}.

\begin{lemma}\label{le:small}
In a finite model \(\B\) of \(\R\) outside \(\V\), let \(n\) be the
least length of \(I\) in a failed instance of \(F_I\) or \(H_{I,z}\).
Then \(|B|\ge 3^n\).
\end{lemma}
\begin{proof}
There is a failure by the basis in Section~\ref{sec:criterion}.
We may assume \(n>0\). Fix a failure and keep its adjusted argument
\(w\) from \eqref{eq:comp}. Put
\[
 b_*=\begin{cases}
 \neg w &\text{for }F_I,\\
 \neg w\wedge\neg\delta_z&\text{for }H_{I,z}.
 \end{cases}
\]
Thus \(b_*\wedge\delta_I=0\). For the \(i\)th occurrence in
\(I=(z_1,\ldots,z_n)\), remove that occurrence and form
\[
               c_i=b_*\wedge\delta_{I\setminus i}.
\]
This is the part of \(b_*\) that survives every other letter and
is lost on applying \(z_i\). If \(c_i=0\), we can apply the
shorter comparison at \(w\) itself. In the \(F\) case this follows
from \(\delta_{I\setminus i}\le w\), and in the \(H\) case from
\(\delta_{I\setminus i}\wedge\neg\delta_z\le w\). Apply \(T_{z_i}\) to the equality. It fixes \(w\) and
commutes with the other actions, giving the failed equality, a
contradiction.

Consequently \(0\ne c_i\le\neg\delta_{z_i}\), whereas
\(c_i\le\delta_{z_j}\) for every \(j\ne i\). These \(n\) Boolean
elements are pairwise disjoint. Assign each of them one of
\(0,1,\alpha\). Let \(u\) be the join of those assigned \(1\), and
let \(J\) consist of the letters assigned \(0\). Meeting both entries
of \(r(L_J(u))\) with \(c_i\) gives, by \eqref{eq:word},
\[
          (0,0),\qquad(c_i,0),\qquad(c_i,c_i)
\]
according as the assignment at \(i\) was \(0,1,\alpha\).
The \(3^n\) assignments thus give distinct states.
\end{proof}

For each nonmember of order at most \(N\), take the minimum length and
the minimum number of variables of an identity true in \(\A\) and
false in that algebra. Write \(\beta(N)\) and \(\nu(N)\) for the
respective maxima. Length counts all occurrences of variables and
operation symbols on both sides \cite{MSW}.

\begin{corollary}
As \(N\to\infty\),
\[
            \nu(N)=\log_3 N+O(1),\qquad \beta(N)=\Theta(\log N).
\]
\end{corollary}
\begin{proof}
A failure of \(\R\) costs a constant. Otherwise the lemma gives a
failed identity with at most \(n+2\) variables and \(O(n+1)\) symbols.
Indeed \(u=g(v)\), the term \(gL_I(0)\) for \(\delta_I\) uses \(v\)
again for the constant, and only a bounded number of copies of the
word occur even with all terms expanded. Conversely, choose the
largest \(k\) with \(3^k+k+1\le N\). Proposition~\ref{pr:split}
forces at least \(k=\log_3 N-O(1)\) distinct variables and hence
at least that many symbols.
\end{proof}

For flat extensions of finite groups with a nonabelian Sylow subgroup,
Jackson \cite[arXiv v2, Theorem 14]{Jackson} proved that equational
complexity is unbounded but \(O((\log N)^3)\). His convention uses
orders less than \(N\).

\section{First-order recognition}\label{sec:fo}

We use equality and the seven operation symbols, with no order on the
universe. Let \(Q(N)\) be the least quantifier rank of a sentence
true precisely of the members of \(\V\) among algebras of order at
most \(N\). Rank measures the nesting of quantifiers, with no bound
on formula length or term depth. We also allow counting quantifiers
\(\exists^{\ge a}x\) for integer thresholds \(a\ge1\), each contributing
one level of nesting.

\subsection*{The upper bound}
A formula can test a long word without naming all its letters at once.
For states \(x,y\) put
\[
\begin{aligned}
 R_0(x,y)&\equiv x=y\ \lor\ \exists z\,(t(z,x)=y),\\
 R_{\ell+1}(x,y)&\equiv \exists v\,(R_\ell(x,v)\land R_\ell(v,y)).
\end{aligned}
\]
This tests reachability in at most \(2^\ell\) steps. Every intermediate
point is a state. The formula
\[
 U_\ell(y)\equiv gy=y\ \lor\
       \exists a\,(ga=a\land R_\ell(h(a),y))
\]
therefore describes a subset of \(\U\). Require \(\R\) and injectivity
of \(r\) on this subset. A failed \(F_I\) gives distinct states
\(L_I(w),w\) with the same record. A failed \(H_{I,z}\) does the same
for \(L_I(w),T_zL_I(w)\), by \eqref{eq:word}. Thus
\(2^\ell\ge 1+\log_3 N\) suffices by Lemma~\ref{le:small}.
The injectivity test has rank at most \(\ell+4\), proving the desired
upper bound since the local laws have fixed rank.

\subsection*{A pair of labelled cubes}
A sentence of fixed rank distinguishes \(\B_k\) from its image
under \(\pi\) by asking for two states with the record of zero.
Instead we give both algebras the same number of copies of each
vector and change only how deletions act on the copies.

For \(k,b\ge2\) and functions \(f_1,\ldots,f_k:[b]\to[b]\), where
\([b]=\{1,\ldots,b\}\), start again from \(Y_0^k\).
Keep one copy of each vector containing a \(1\). Replace every vector
in \(\{0,\alpha\}^k\) by \(b\) copies \((S,c)\), where \(S\subseteq[k]\)
is its set of \(\alpha\)-positions and \(c\in[b]\) is a label.
Adjoin the same \(k\) parameters as before. The resulting algebra
\(\B(f_1,\ldots,f_k)\) has order
\begin{equation}\label{eq:size}
                          3^k+(b-1)2^k+k.
\end{equation}

The retraction \(d\) fixes every copy of every vector and sends
each parameter to \((\varnothing,1)\).
Apply \(g,q,h,m,j\) coordinatewise, ignoring labels and reading
parameters as zero. Of the possible outputs only the Boolean zero
and \(h(\zer)\) need labels. Give them label \(1\), so the latter is
\(([k],1)\).
As before, \(t(z,x)=T_z(dx)\), states act identically, and \(T_{e_i}\)
deletes \(\alpha\) in position \(i\) on unlabelled vectors. On labelled
vectors set
\begin{equation}\label{eq:label}
 T_{e_i}(S,c)=
 \begin{cases}
 (S\setminus\{i\},f_{|S|}(c))&i\in S,\\
 (S,c)&i\notin S .
 \end{cases}
\end{equation}
The actions commute even though the functions need not. Removing
two present coordinates at size \(s\) applies \(f_{s-1}\circ f_s\)
in either order. Once removed, a coordinate can have no further
effect. These observations verify the action laws, including
idempotence. The actions fix the Boolean vectors and \(T_{e_i}\)
fixes \(d(e_i)\). Forgetting labels gives a homomorphism into \(\A^k\)
as in Section~\ref{sec:split}. It is injective on \(G\). Thus all equations
between Boolean values follow there. The remaining retraction and
\(h\)-laws follow directly from the output convention. This verifies
\(\R\).

\begin{lemma}\label{le:end}
The labelled algebra belongs to \(\V\) exactly when
\[
                       (f_1\circ\cdots\circ f_k)(1)=1.
\]
Removing any one parameter leaves a subalgebra in \(\V\).
\end{lemma}
\begin{proof}
Every starting vector in \(h(G)\) except \(h(\zer)\) has a \(1\)
which no deletion removes. The descendants of \(h(\zer)\) at a
support of size \(s\) have the single label
\((f_{s+1}\circ\cdots\circ f_k)(1)\).
The record determines the underlying vector. A repeated record in
\(\U\) is therefore possible only at empty support, where the
descendant must agree with the Boolean zero. This gives the test by
Theorem~\ref{th:represent}. Without \(e_j\) the top retains coordinate
\(j\) and cannot reach empty support.
\end{proof}

\subsection*{The lower bound}
Use two labels. In \(\B^+\) take every \(f_i\) to be the identity.
In \(\B^-\) change only \(f_1\) to the transposition. Only \(\B^+\)
belongs to \(\V\). The subalgebra of \(\B^-\) generated by the
parameters is precisely the split cube of Section~\ref{sec:split},
with \(*=(\varnothing,2)\).

For each \(j\) there is an isomorphism
\[
 \phi_j:\B^-\setminus\{e_j\}\ \longrightarrow\
                          \B^+\setminus\{e_j\}.
\]
Fix the unlabelled vectors and the remaining parameters. At support
\(S\), exchange the two labels exactly when
\begin{equation}\label{eq:swap}
                         S\ne\varnothing,\qquad j\notin S .
\end{equation}
This fixes both the top and the bottom labels. An available deletion
cannot change whether \(j\in S\). It changes the rule in \eqref{eq:swap} only
when it removes the last coordinate. The exchange then cancels the
transposition in \(\B^-\).

\begin{lemma}\label{le:game}
If \(k\ge2^r\), the two algebras agree on every sentence of
quantifier rank at most \(r\), including those with unary counting.
\end{lemma}
\begin{proof}
We combine the algebraic game of Ham and Jackson \cite[\S5]{HJ}
with the bijection method of Hella \cite{Hella}. In each round
we pair the whole universes by a bijection before a new element
is chosen. The aim is to keep all selected pairs within a single
\(\phi_j\), so they agree on every term equation.

For tuples already paired in the two algebras let \(J\) be the set
of \(j\) for which \(\phi_j\) is defined on the first tuple and sends
it to the second. We claim agreement on formulas of rank at most
\(s\) whenever \(|J|\ge2^s\).

For \(s=0\) a single surviving isomorphism suffices. Its domain is a
subalgebra, so it preserves all term equations, regardless of term
depth. For \(s>0\) choose a bijection of the \emph{whole} universes
before the next element is chosen. Fix all parameters and unlabelled
vectors. Over each support use the more frequent of the two permutations
among the surviving \(\phi_j\), breaking ties arbitrarily. This extends
every pairing already made.

For any new matched pair at least half the indices survive. This
follows from the majority choice for a labelled element, and a
parameter removes at most its own index from a set of size at least
two. The same bijection works for every formula of rank at most
\(s-1\). By induction it pairs up the satisfying extensions of each
such formula, so their counts agree. This proves the quantifier step, and Boolean
connectives preserve agreement.
\end{proof}

For \(N\ge15\) take \(k\) maximal with \(3^k+2^k+k\le N\). Then
\(k=\log_3 N+O(1)\) and \(Q(N)>\lfloor\log_2 k\rfloor\)
even with counting. This proves Theorem B.

\subsection*{Operation tables}
We now allow a separate circuit for each order, with the elements
numbered. Encode each operation \(F\) by the bits \([F(\bar a)=v]\)
for all input tuples \(\bar a\) and possible outputs \(v\). Disjunctions
and equality tests convert between these tables and binary output
indices in constant depth and polynomial size. Write \(\AC\) for
nonuniform polynomial-size circuits of bounded depth with unbounded
fan-in AND and OR gates and negations.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:resource}
On finite operation tables, membership in \(\V\) is decidable in
deterministic logarithmic space and lies outside \(\AC\). The lower bound holds even on inputs
satisfying all identities of \(\A\) in at most \(r\) variables, for
any fixed \(r\).
\end{proposition}

\begin{proof}
First test the fixed laws \(\R\). For a target state \(p\), let
\(S_p=\{z:T_zp=p\}\). For \(x\in Y\),
\[
                        x\leadsto p\quad\Longleftrightarrow\quad
                        T_{S_p}x=p ,
\]
where the right side applies each letter of \(S_p\) once. Every
successful word uses only such letters. Any extra ones can be
commuted to the end, where they fix \(p\).
Thus by \eqref{eq:word},
\[
        p\in\U\quad\Longleftrightarrow\quad p\in G\quad\text{or}\quad h(gp\wedge\neg qp)\leadsto p.
\]
Check all pairs of distinct states in \(\U\) for equality of records.
One scan evaluates \(T_{S_p}\), storing the target, current state
and loop index. A constant number of indices suffices for the test,
using \(O(\log|B|)\) bits with read-only access to the tables.

By Lemma~\ref{le:end}, a circuit for membership could follow a
point through a sequence of permutations. We use the lower bound
for this problem in its graph form. Consider \(k+1\) layers of \(b\) vertices each,
with a perfect matching between consecutive layers and no other
edges. The task is to output all \(b^2\) connectivity bits between
the first and last layers. For each fixed depth \(D\), Beame,
Impagliazzo and Pitassi \cite[\S\S2.1, 3 and Theorem 3.5]{BIP} give a
size lower bound of \(b^{c_D k^{a_D}}\) for positive constants
\(a_D,c_D\) and sufficiently large \(b,k\) with \(k\le\log b\).
Take \(k=\lfloor\sqrt{\log_2 b}\rfloor\). This gives a superpolynomial bound in \(b\).

View the matchings as permutations \(f_k,\ldots,f_1\) in traversal order.
Use the matching matrices as input, with bits \([f_s(c)=c']\).
Every bit in the tables of \(\B(f_1,\ldots,f_k)\) is fixed except for
entries of \(t\). For \(i\in S\), the bit testing
\[
                 t(e_i,(S,c))=(S\setminus\{i\},c')
\]
is exactly \([f_{|S|}(c)=c']\), by \eqref{eq:label}. Thus each table bit is a constant
or an input bit, so no gates are needed to build the tables.
Since \(2^k\le b\) and \(3^k\le b^2\), the order in \eqref{eq:size}
is \(O(b^2)\). The operations have arity at most two, so the tables
use \(O(b^6)\) bits. For large \(b\), \(k>r\) and Lemma~\ref{le:end}
gives the promised local agreement.

By Lemma~\ref{le:end} a membership circuit tests whether \(1\)
reaches \(1\). We use the copying argument of \cite[Lemma 3.1]{BIP}.
To test whether \(i\) reaches \(j\), choose permutations \(\sigma,\tau\) with
\(\sigma(1)=i\) and \(\tau(j)=1\). Replace \(f_k\) by \(f_k\circ\sigma\)
and \(f_1\) by \(\tau\circ f_1\). For \(k\ge2\) this only
permutes the input bits for the first and last matchings. Thus \(b^2\) copies of a
polynomial-size membership circuit would give all the output bits
in polynomial size, a contradiction.
\end{proof}

\section{An idempotent counterexample}\label{sec:lift}

No operation of \(\A\) takes the value \(e\), whereas an idempotent
operation takes every value. We recover the old operations by
fixing one input at a new point.

Let \(\mathbf C\) have at least two elements and a finite signature
without nullary symbols. Adjoin a point \(\mk\).
Call \(\mk\) marked and the elements of \(C\) ordinary.
On \(C\cup\{\mk\}\) define \(\widehat{\mathbf C}\) by a selector \(p\)
and one \((n+1)\)-ary operation \(\widehat f\) for each \(n\)-ary \(f\).
\[
 p(z,x,y)=\begin{cases}x&z\ne\mk,\\y&z=\mk,\end{cases}
 \qquad
 \widehat f(z,\bar x)=
 \begin{cases}
 x_1& z\ne\mk,\\
 \mk& z=\mk,\ \text{some }x_i=\mk,\\
 f(\bar x)& z=\mk,\ \text{all }x_i\ne\mk .
 \end{cases}
\]
These operations are idempotent. Mekler and Nelson \cite[case IV]{MN}
use a selector with a named point. Here no constant names \(\mk\).
McKenzie's reduction to groupoids \cite{Type} also preserves finite
basability and adds a new top to the congruence lattice.

\Needspace{9\baselineskip}
Write \(\mathcal K=\Var(\mathbf C)\) and
\(\W=\Var(\widehat{\mathbf C})\).
\begin{proposition}\label{pr:transfer}
\(\mathcal K\) is finitely based if and only if \(\W\) is.
The same holds for first-order definability on finite algebras.
For \(N\ge2\) the least quantifier ranks for \(\mathcal K\) through order \(N-1\)
and \(\W\) through order \(N\) differ by \(O(1)\), with or without
unary counting.
\end{proposition}

\begin{proof}
For every algebra \(\B\) in the original signature, even a singleton,
\begin{equation}\label{eq:transfer}
                 \widehat{\B}\in\W\quad\Longleftrightarrow\quad
                 \B\in\mathcal K .
\end{equation}
For the reverse implication realize \(\B\) as a quotient of a subalgebra
of a nonempty power of \(\mathbf C\). Add the all-\(\mk\) tuple to that
subalgebra in the corresponding power of \(\widehat{\mathbf C}\)
and extend the quotient map by sending this tuple to \(\mk\).

For the forward implication, translate an identity of \(\mathbf C\)
by replacing every \(f\) with \(\widehat f(z,-)\) for the same new
variable \(z\). Require the translated equality only when \(z\)
is marked and every old variable is ordinary, including variables
occurring on just one side. Such a restriction is equational.
To require \(s_1=s_2\) for ordinary \(x\), write
\(p(x,s_1,v)=p(x,s_2,v)\). To require it for marked \(x\), exchange
the branches. For example, in the case \(\mathbf C=\A\), put
\(u(x)=\widehat g(z,x)\). The lift of \(gg(x)=g(x)\) is
\[
  p(z,v,p(x,u(u(x)),v))=p(z,v,p(x,u(x),v)).
\]
Here \(v\) is a fresh variable. Nest these tests for all the
variables of an identity. The guarded identity holds in \(\widehat{\mathbf C}\), so if
\(\widehat{\B}\in\W\) we may put \(z=\mk\) and recover the original
identity on \(\B\).

\lead{The factors}
In a product, \(z\) may be marked in only some coordinates.
Its selector separates those coordinates from the others. For fixed \(z\) put
\(P(x,y)=p(z,x,y)\). To recover this splitting, require
\begin{equation}\label{eq:rect}
\begin{gathered}
 P(x,x)=x,\qquad P(P(x,y),P(u,v))=P(x,v),\\
 P(F(\bar x),F(\bar y))=F(P(x_1,y_1),\ldots,P(x_n,y_n))
\end{gathered}
\end{equation}
for each \(n\)-ary basic operation \(F\) in the new language, including \(p\). These are
the identities of a decomposition operation. For the version with
named constants see \cite[Proposition 3.6]{BL}.
All hold in \(\widehat{\mathbf C}\).

For any fixed \(a\), the kernels of \(x\mapsto P(x,a)\) and
\(x\mapsto P(a,x)\) are the relations \(P(x,y)=y\) and \(P(x,y)=x\),
respectively. The last identity in \eqref{eq:rect} makes them
congruences. Their intersection is equality, and \(P(x,y)\) realizes
the first class of \(x\) and the second class of \(y\). They are
therefore complementary factor congruences. Hence in
a nontrivial directly indecomposable model each \(P\) is a projection.
Call its parameter ordinary for the first projection and marked
for the second.

In addition to idempotence and \eqref{eq:rect} impose the following
rules. Each row abbreviates an identity with nested branch tests.
\[
\begin{array}{l@{\qquad}l}
 z,w\text{ marked} & z=w,\\
 z\text{ ordinary} &\widehat f(z,\bar x)=x_1,\\
 z,x_i\text{ marked} &\widehat f(z,\bar x)=z \quad(1\le i\le n),\\
 z\text{ marked, all }x_i\text{ ordinary}
   &p(\widehat f(z,\bar x),u,v)=u .
\end{array}
\]
For example, the first line is the identity
\(p(z,v,p(w,v,z))=p(z,v,p(w,v,w))\).
Call these and the preceding laws the \emph{structure equations}.
Consider any nontrivial model in which every selector \(P\) is a
projection. If all elements are ordinary, the operations are
projections. Otherwise there is just one marker, and the last line
says the ordinary elements are closed under the operations obtained
by fixing that marker. The model is therefore \(\widehat{\B}\)
for the algebra \(\B\) on its ordinary elements. This classification
applies in particular to all nontrivial directly indecomposable models.

Any congruence of \(\widehat{\B}\) identifying the marker with an
ordinary element is universal by \(p\). All proper congruences
are exactly the congruences of \(\B\) extended by a singleton
marker class. It follows from \eqref{eq:transfer} that the
subdirectly irreducible members of \(\W\) are
\begin{equation}\label{eq:plus}
  \mathbf P,\qquad \widehat{\mathbf 1},\qquad
  \widehat{\B}\quad(\B\text{ subdirectly irreducible in }\mathcal K),
\end{equation}
where \(\mathbf P\) is a pair of ordinary elements and \(\mathbf 1\)
is the one-element algebra. Here we use \(|C|\ge2\) to obtain
\(\mathbf P\) as a subalgebra of \(\widehat{\mathbf C}\). In a projection algebra every equivalence
is a congruence, so only the two-element one is irreducible.
The two exceptional algebras differ on \(p\).
In a marked factor the unique marker recovers the old algebra, so
the list has no duplicates.

\lead{Finite bases and finite sentences}
The structure equations and the guarded lifts of any
basis of \(\mathcal K\) axiomatize \(\W\). Indeed each irreducible
model lies in \(\W\) by the description above and \eqref{eq:transfer},
and all the equations hold in the generator. Conversely, given a
finite basis of \(\W\), consider every pattern of marked variables
in each of its identities. In \(\widehat{\B}\) each term
reduces to the marker or to an ordinary term. Both sides are of the
same kind since they agree in \(\widehat{\mathbf C}\).
By \eqref{eq:transfer} the resulting ordinary identities form a
finite basis of \(\mathcal K\).

The same case distinction translates a first-order test on
\(\widehat{\B}\) to one on \(\B\), splitting each quantifier into
the marker case and the ordinary case. For a threshold \(a\), require \(a\) ordinary witnesses, or
\(a-1\) ordinary witnesses if the marker is also a witness.
A zero threshold means true. This translation does not increase
quantifier rank.

For the converse on finite inputs, check the structure equations
and split every nonprojection selector using \eqref{eq:rect}. Each
split gives a direct product of smaller factors, so the process
terminates. In each remaining nontrivial factor all selectors are
projections, so the factor is a projection algebra or some
\(\widehat{\B_i}\). Projection algebras belong to \(\W\)
since they embed in powers of \(\mathbf P\). We show how a sentence
can inspect each \(\B_i\) without being given the decomposition.

Write \(M(a)\) for the set of factors in which \(a\) is marked. Put
\[
\begin{aligned}
 E(a)&\equiv \forall x\,\forall y\,(p(a,x,y)=x),\\
 a\preceq b&\equiv \forall x\,\forall y\,(p(a,x,p(b,x,y))=p(a,x,y)).
\end{aligned}
\]
The first test means \(M(a)=\varnothing\), the second
\(M(a)\subseteq M(b)\). For instance a coordinate in
\(M(a)\setminus M(b)\) witnesses failure of the second test by
taking unequal values of \(x,y\) there. Every subset of the marked
factors occurs, since the product is direct. Hence
\[
 \operatorname{Atom}(z)\equiv
 \neg E(z)\land\forall w\,\bigl((w\preceq z\land\neg E(w))
                                    \ \longrightarrow\ z\preceq w\bigr)
\]
says precisely that \(M(z)=\{i\}\) for some \(i\).

Fix such a \(z\) and any \(a\). The equation \(p(z,a,x)=x\)
fixes every coordinate except \(i\) at its value in \(a\). By
idempotence its solutions form a subalgebra isomorphic to
\(\widehat{\B_i}\), with marker \(m_0=p(z,a,z)\).
For a sentence \(\varphi\) in the old language, let \(\varphi^{z,a}\)
restrict quantifiers to \(p(z,a,x)=x\) and \(x\ne m_0\), and interpret
\(f\) by \(\widehat f(m_0,-)\). This tests \(\varphi\) on \(\B_i\).
The domain restriction is quantifier-free, even for counting.

Thus, in addition to the structure equations, require
\[
        \forall z\,\forall a\,
                (\operatorname{Atom}(z)\longrightarrow\varphi^{z,a}).
\]
By \eqref{eq:transfer} this checks all marked factors. The other
factors, including the singleton, require no further test.
For inputs of order at most \(N\), each \(\B_i\) has order at most
\(N-1\). The added quantifier rank is bounded independently of
\(\varphi\). The translation in the opposite direction takes an input
of order at most \(N-1\) to one of order at most \(N\) and costs no
extra rank.
\end{proof}

\subsection*{The five-element algebra}
With \(\mathbf C=\A\), Proposition~\ref{pr:transfer} and
\eqref{eq:plus} prove Theorem~C except for the assertion on proper
subvarieties. Let \(\mathcal X\) be such a subvariety of \(\W\).

If \(\widehat{\B}\in\mathcal X\) for some \(|B|\ge2\), then both
exceptional factors in \eqref{eq:plus} belong to \(\mathcal X\).
Take two ordinary elements for \(\mathbf P\), and collapse the
ordinary part for \(\widehat{\mathbf 1}\).
The class of all \(\mathbf E\) with
\(\widehat{\mathbf E}\in\mathcal X\) is a proper subvariety of
\(\V\). Subalgebras and quotients lift directly, and for a nonempty
product adjoin the all-marker tuple as in \eqref{eq:transfer}.
The trivial algebra is included and \(\A\) is excluded.
Corollary~\ref{cor:proper} gives a finite basis. Its guarded lifts
and the structure equations define \(\mathcal X\), as one sees on
the irreducible factors.

Otherwise only \(\mathbf P\) and \(\widehat{\mathbf 1}\) are possible.
Add the guarded law making any two ordinary elements equal in the
presence of a marked element. This allows precisely those two
irreducibles. To exclude \(\mathbf P\) require equality of ordinary
elements whether or not a marker is present. To exclude
\(\widehat{\mathbf 1}\) impose \(p(z,x,y)=x\). This proves Theorem C.

\Needspace{13\baselineskip}
\section{Concluding remarks}

Fix a variety of finite signature with a finite residual bound.
\emph{Can membership always be decided in deterministic logarithmic
space on operation tables?} A negative answer would separate
\(\mathsf L\) from \(\mathsf P\), since subdirect decomposition
\cite[Corollary 13]{Demel} reduces membership in polynomial time to
checking a finite list \cite[\S1.2]{HJ}. Ham and Jackson
\cite[Question 3.4]{HJ} ask when one can construct the quotients
themselves in logarithmic space.

\emph{Under the same hypotheses, does a Taylor term suffice for
first-order definability on finite algebras?} A Taylor term \(f\) is idempotent and for each
coordinate \(i\) satisfies an identity \(f(\bar u)\approx f(\bar v)\)
with entries in \(\{x,y\}\) and \(u_i\ne v_i\). Neither example has
such a term. Every idempotent term on \(\Z\) and every term on two
ordinary elements of \(\widehat{\A}\) is a projection.
A finite basis gives a single sentence, so a negative answer would
also settle the finite basis question of McNulty \cite[p.~28]{Juggler}
and Willard \cite[Problem 5.4]{Extending}. Willard asks for omission
of type~1, equivalent here to a Taylor term since the variety is
locally finite \cite[\S1]{KMM}.

\section*{AI statement}
GPT-6.3 Astra, Gemini 4 Neon and Claude Opus 5.5 assisted with this work.
Their contributions included constructing the examples, developing and checking
the proofs, and writing the paper.
The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}